\documentclass[11pt]{amsart}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage{amssymb,amsmath,booktabs}
\usepackage[margin=1.1in]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={There is no symmetric configuration 93-10},pdfauthor={John Tripodo},pdfsubject={Unrestricted symmetric configuration nonexistence}}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\usepackage{url}
\makeatletter\g@addto@macro{\UrlBreaks}{\do\_\do\.\do\/\do\-}\makeatother
\DeclareUrlCommand\lean{\urlstyle{tt}}

\title{There is no symmetric configuration $93_{10}$}
\author{John Tripodo}
\thanks{ORCID: \href{https://orcid.org/0009-0006-9180-4953}{0009-0006-9180-4953}.}
\date{26 November 2026.}

\begin{document}

\begin{abstract}
A symmetric configuration $v_k$ is a set of $v$ points and $v$ lines, with $k$ points on every
line and $k$ lines through every point, such that two points lie on at most one common line.
We prove that no configuration $93_{10}$ exists. No cyclicity or automorphism is assumed. The
parameters have deficiency two, $v=k^2-k+3$, and we use the method of our earlier paper on
$59_8$: the points not collinear with a given point form a $2$-regular ``leave'' graph, its
cycle lengths obey exact moment and periodicity conditions, and the incidence matrix gives a
factorization $G=BB^{\top}$ of an explicit integer Gram matrix $G$ built from those cycles.
For $93_{10}$ the conditions leave $37$ possible cycle structures. Ten have an even number of
cycles and fail a determinant condition, $25$ fail a local quadratic-form count modulo $49$ or
$625$, one fails a cross-moment identity, and the last, three $31$-cycles, is excluded by a
finite analysis of circulant blocks. The entire nonexistence proof, including every finite computation on its formal
proof path, is checked by the Lean~4 kernel with the standard axioms only.
The text also gives alternative arithmetic cross-checks. We also record smaller results proved in Lean by the same method: every $113_{11}$
has a Hamiltonian leave graph, and a $75_9$ cannot have one. We also formalize, for two
$75_9$ profiles, the parity theorem of Philbrook and Peet.
\end{abstract}

\maketitle

\section{Introduction}

A \emph{symmetric configuration} $v_k$ consists of $v$ points and $v$ lines such that every
line contains $k$ points, every point is on $k$ lines, and two distinct points are on at most
one common line. Equivalently, it is a $v\times v$ matrix $A$ with entries in $\{0,1\}$, all row
and column sums equal to $k$, and no all-ones $2\times 2$ submatrix. Counting the points
collinear with a fixed point gives $v\ge k^2-k+1$, with equality exactly for projective planes of
order $k-1$. The integer $d=v-(k^2-k+1)$ is the \emph{deficiency}. For each $k$ the existence of
$v_k$ is known for all large $v$, and the open cases sit just above the projective-plane bound;
see Gropp~\cite{Gropp} and the tables of Davydov, Faina, Giulietti, Marcugini and
Pambianco~\cite{DFGMP-constr,DFGMP}.

\begin{theorem}\label{thm:main}
There is no symmetric configuration $93_{10}$. Equivalently, there is no $93\times 93$ matrix
with entries in $\{0,1\}$, exactly ten ones in each row and column, and no all-ones
$2\times 2$ submatrix.
\end{theorem}

\subsection*{Prior work}
Davydov et al.\ distinguish \emph{cyclic} configurations, whose incidence matrix is circulant,
from arbitrary ones. Their 2014 tables~\cite{DFGMP} list $93^c_{10}$ among the parameters
for which no \emph{cyclic} configuration exists; this does not address noncyclic
configurations. The parameter-spectrum table of Funk, Labbate and Napolitano~\cite{FLN}
marks $93$ at degree ten as unresolved for general configurations. In our earlier paper~\cite{T59}
we proved that no $59_8$ exists, by the method used here; Kaski and \"Osterg{\aa}rd~\cite{KO}
had earlier excluded $33_6$ by exhaustive search, and Philbrook and Peet~\cite{PP} proved that
the leave graph of a deficiency-two configuration has an odd number of cycles (apart from
$9_3$). The determinant and local quadratic-form techniques used by Franceti\'c, Herke and
Horsley~\cite{FHH} for symmetric pair coverings are a methodological precursor of
Section~\ref{sec:odd}.

In graph terminology the excluded incidence graph is a $10$-regular bipartite graph on
$186$ vertices of girth six: no $4$-cycle is possible, and the Moore bound rules out
girth eight. Its order is four above the girth-six Moore bound $2(1+9+9^2)=182$.
Filipovski~\cite{Filipovski} studied the spectral restrictions on such excess-four
bipartite graphs via their excess cycles; his cyclic and bicyclic nonexistence theorems
do not give the unrestricted girth-six exclusion here.

\subsection*{Companion results}
The same front half, with $k$ changed, applies to $113_{11}$ and $75_9$. Two companion statements are
complete in Lean. A third, Theorem~\ref{thm:75par}, is a special case of the parity theorem of
Philbrook and Peet~\cite[Theorem~6.1]{PP}, which we formalize. They are discussed in
Section~\ref{sec:companions}.

\begin{theorem}\label{thm:113}
In every configuration $113_{11}$ the leave graph is a single $113$-cycle.
\end{theorem}

\begin{theorem}\label{thm:75}
There is no $(75,9)$ modular Golomb ruler, that is, no $9$-subset of $\Z/75\Z$ whose nonzero
differences are distinct; equivalently, there is no cyclic $75_9$. Moreover no configuration
$75_9$ has a Hamiltonian leave graph.
\end{theorem}

\begin{theorem}[Philbrook--Peet~{\cite[Theorem~6.1]{PP}}, formalized here]\label{thm:75par}
No configuration $75_9$ has a leave graph with cycle lengths $6^{11}+3^3$ or $6^9+3^7$.
\end{theorem}

The ruler statement in Theorem~\ref{thm:75} is known: Buratti and Stinson~\cite[Table~1]{BS}
list no $(v,9)$ modular Golomb ruler for $74\le v\le 79$. What is new in Theorem~\ref{thm:75} is
the machine-checked proof and the reduction from Hamiltonian leaves to rulers. (The equivalence between cyclic configurations and modular Golomb
rulers is standard and is not part of the Lean development.) We do not claim a standalone formal nonexistence proof for $113_{11}$ or any unrestricted result for $75_9$; see
Remark~\ref{rem:open}.

\subsection*{Organization}
Section~\ref{sec:general} recalls the general conditions from~\cite{T59}.
Section~\ref{sec:93} proves Theorem~\ref{thm:main}. Section~\ref{sec:companions} treats the
companion results and the open cases. Section~\ref{sec:lean} maps each step to its Lean theorem
and gives the build instructions and the axiom audit.

\section{Necessary conditions at deficiency two}\label{sec:general}

Throughout, $A$ is the incidence matrix of a symmetric configuration $v_k$ with
$v=k^2-k+3$, rows indexing lines and columns indexing points. Lemmas~\ref{lem:gram}--\ref{lem:period} are also in~\cite[Section~2]{T59}; for completeness
their proofs are given in Appendix~\ref{app:front}.

\begin{lemma}[leave graphs]\label{lem:gram}
Each line (row) is disjoint from exactly two other lines. Let $R$ be the adjacency matrix of the graph
on rows joining disjoint rows, and $C$ the same on columns. Both graphs are $2$-regular and
simple, hence disjoint unions of cycles of length at least $3$, and
\begin{equation}\label{eq:gram}
AA^{\top}=(k-1)I+J-R,\qquad A^{\top}A=(k-1)I+J-C .
\end{equation}
Moreover $RA=AC$, and $R$ and $C$ have the same multiset of cycle lengths
$L=(\ell_1,\dots,\ell_c)$, a partition of $v$ into parts $\ge 3$. We call $L$ the
\emph{profile}.
\end{lemma}

Order rows and columns cycle by cycle, in cyclic order around each cycle, so that row cycle $i$
and column cycle $i$ both have length $\ell_i$, and write $A=(A_{ij})$ in blocks.

\begin{lemma}[block structure]\label{lem:block}
Each block $A_{ij}$ has constant row sum $u_{ij}$ and constant column sum $v_{ij}$, with
$\ell_iu_{ij}=\ell_jv_{ij}$ and $0\le u_{ij},v_{ij}\le k$. For every row cycle $i$,
\begin{equation}\label{eq:m}
\sum_j \ell_j v_{ij} = k\,\ell_i,\qquad
\sum_j \ell_j v_{ij}^2 = \ell_i(\ell_i+k-3),
\end{equation}
and for distinct row cycles $i\neq h$,
\begin{equation}\label{eq:cross}
\sum_j \ell_j v_{ij}v_{hj}=\ell_i\ell_h .
\end{equation}
\end{lemma}

\begin{lemma}[periodicity]\label{lem:period}
If $g=\gcd(\ell_i,\ell_j)$ then $A_{ij}$ is invariant under shifting its rows by $g$. Hence for
every row cycle $i$ and $0<\delta<\ell_i$,
$Q_i(\delta)=\sum_{j:\ \gcd(\ell_i,\ell_j)\mid\delta} u_{ij}\le 1$.
\end{lemma}

Two consequences are used repeatedly.

\begin{lemma}[no $4$-cycles]\label{lem:four}
If $k\ge 4$, the profile has no part equal to $4$.
\end{lemma}

\begin{proof}
For a row cycle with $\ell_i=4$, \eqref{eq:m} gives $\sum_j\ell_jv_{ij}=4k$ and
$\sum_j\ell_jv_{ij}^2=4(k+1)$, so $\sum_j\ell_jv_{ij}(v_{ij}-1)=4$. Every term with
$v_{ij}\ge 2$ is at least $3\cdot 2=6$, so all $v_{ij}\le 1$, and then the two sums are equal,
which is false.
\end{proof}

\begin{lemma}[profile Gram matrix]\label{lem:gramfactor}
Let $Z_L$ be the adjacency matrix of the disjoint union of cycles of lengths $\ell_1,\dots,\ell_c$,
and put $G_L=(k-1)I+J-Z_L$. If a configuration with profile $L$ exists, then $G_L=BB^{\top}$ for
a square $v\times v$ integer matrix $B$.
\end{lemma}

\begin{proof}
Take $B$ to be $A$ with rows and columns reordered as above; then $BB^{\top}=G_L$
by \eqref{eq:gram}.
\end{proof}

Lemma~\ref{lem:gramfactor} turns any arithmetic obstruction to $G_L=BB^{\top}$ over $\Z$ into an
exclusion of the profile $L$. For $93_{10}$ we have $G_L=9I+J-Z_L$.

\section[Proof of nonexistence for 93-10]{Proof of Theorem~\ref{thm:main}}\label{sec:93}

Let $v=93$ and $k=10$.

\subsection{Profile coverage}
There are $1{,}998{,}184$ partitions of $93$ into parts $\ge 3$. For a partition $L$ and a part
$a\in L$, call a vector $(v_j)_j$ indexed by the parts of $L$ \emph{admissible for $a$} if
$v_j\le 10$, $a u_j=\ell_jv_j$ for an integer $u_j\le 10$, the two identities~\eqref{eq:m}
hold, and the period bound of Lemma~\ref{lem:period} holds.

\begin{proposition}[coverage]\label{prop:coverage}
If $L$ has no part $4$ and every part of $L$ has an admissible vector, then $L$ is one of the $37$
profiles in Table~\ref{tab:profiles}.
\end{proposition}

This is a finite search over partitions. In Lean it is a search tree with $4{,}176$ nodes, each
checked by the kernel (Section~\ref{sec:lean}). By Lemmas~\ref{lem:block}--\ref{lem:four}, the
profile of a $93_{10}$ is one of these $37$.

\paragraph{How to read the coverage search.}
For one row length $a$ and a column length $b$, write $g=\gcd(a,b)$.
The edge count $a u=b v$ permits exactly the integer pairs
\[
(u,v)=\bigl((b/g)t,(a/g)t\bigr),\qquad 0\le u,v\le 10 .
\]
If $g<a$, apply the period bound to the shift $g$. It forces $u\le1$.
A nonzero choice is therefore possible only on a proper divisor $b=d$ of $a$,
where it is $(u,v)=(1,a/d)$ and requires $a/d\le10$.
No divisor length can be used twice. Two used divisor lengths $d,e$ are compatible
exactly when $\operatorname{lcm}(d,e)=a$: a smaller common multiple is a shift
that would count both, and these are the only possible violations of the period bound.
The remaining nonzero columns have length $b=qa$; each has
$(u,v)=(qt,t)$ for $0\le t\le\lfloor 10/q\rfloor$, with no period restriction.

Thus choose a set $S$ of available, pairwise compatible proper divisors,
and one $t_j$ for each available multiple $q_j a$. The two moment identities,
after division by $a$ and subtraction, become
\[
|S|+\sum_j q_jt_j=10,\qquad
\sum_{d\in S}(a/d-1)+\sum_j q_jt_j(t_j-1)=a-3 .
\]
In particular, the feasibility test for one row needs only the two budgets
$(10,a-3)$. Starting at $(0,0)$, each multiple offers increments
$(qt,qt(t-1))$; discard states exceeding either budget. For each allowed $S$,
test whether the corresponding leftover budget is reached. Repeated multiples
can be treated as separate factors, or their multiplicity can be capped at
$\lfloor 10/q\rfloor$, since each nonzero choice consumes at least $q$ units of
the first budget. Both directions of this reduction hold; it is the same
local test, not an additional exclusion. The certified search remains the
Lean procedure in Proposition~\ref{prop:coverage}.

\begin{table}[ht]
\centering
\small
\begin{tabular}{llllll}
\toprule
profile & $c$ & excluded by & profile & $c$ & excluded by\\
\midrule
$3^{31}$ & 31 & contrast mod $625$ & $6^{14}+3^{3}$ & 17 & contrast mod $625$ \\
$5^{9}+3^{16}$ & 25 & contrast mod $49$ & $12^{5}+6^{4}+3^{3}$ & 12 & $c$ even \\
$6^{8}+3^{15}$ & 23 & contrast mod $625$ & $12^{6}+6^{2}+3^{3}$ & 11 & contrast mod $625$ \\
$6^{9}+3^{13}$ & 22 & $c$ even & $12^{7}+3^{3}$ & 10 & $c$ even \\
$5^{12}+3^{11}$ & 23 & contrast mod $625$ & $24^{3}+12+3^{3}$ & 7 & contrast mod $625$ \\
$6^{10}+3^{11}$ & 21 & contrast mod $625$ & $21^{4}+3^{3}$ & 7 & contrast mod $625$ \\
$7^{9}+3^{10}$ & 19 & Prop.~\ref{prop:mixed} & $15^{5}+5^{3}+3$ & 9 & contrast mod $625$ \\
$9^{7}+3^{10}$ & 17 & contrast mod $625$ & $30^{2}+15+10+5+3$ & 6 & $c$ even \\
$6^{11}+3^{9}$ & 20 & $c$ even & $6^{15}+3$ & 16 & $c$ even \\
$6^{12}+3^{7}$ & 19 & contrast mod $625$ & $12^{5}+6^{5}+3$ & 11 & contrast mod $625$ \\
$12^{5}+6^{2}+3^{7}$ & 14 & $c$ even & $12^{6}+6^{3}+3$ & 10 & $c$ even \\
$9^{8}+3^{7}$ & 15 & contrast mod $625$ & $9^{10}+3$ & 11 & contrast mod $625$ \\
$12^{6}+3^{7}$ & 13 & contrast mod $625$ & $18^{4}+9^{2}+3$ & 7 & contrast mod $625$ \\
$15^{5}+3^{6}$ & 11 & contrast mod $49$ & $27^{3}+9+3$ & 5 & contrast mod $625$ \\
$6^{13}+3^{5}$ & 18 & $c$ even & $15^{6}+3$ & 7 & contrast mod $625$ \\
$12^{5}+6^{3}+3^{5}$ & 13 & contrast mod $625$ & $30^{3}+3$ & 4 & $c$ even \\
$9^{9}+3^{4}$ & 13 & contrast mod $625$ & $31^{3}$ & 3 & Sec.~\ref{sec:31} \\
$18^{4}+9+3^{4}$ & 9 & contrast mod $625$ & $93$ & 1 & contrast mod $625$ \\
$27^{3}+3^{4}$ & 7 & contrast mod $625$ & & & \\
\bottomrule
\end{tabular}
\caption{The $37$ profiles left by Proposition~\ref{prop:coverage}, with the number $c$ of cycles
and the argument that excludes each. Exponents denote repeated parts.}
\label{tab:profiles}
\end{table}

\subsection{Profiles with an even number of cycles}\label{sec:even}

\begin{proposition}\label{prop:even}
If $G_L=9I+J-Z_L$ has an integral factorization $G_L=BB^{\top}$ with $B$ a square integer
matrix, then $c$ is odd.
\end{proposition}

\begin{proof}
The eigenvalues of $G_L$ are $9+93-2=100$ on the all-ones vector; $9-2=7$ on the
$(c-1)$-dimensional space of vectors that are constant on each cycle and orthogonal to the
all-ones vector; and $9-2\cos(2\pi t/\ell)$ for $1\le t\le\ell-1$ on each cycle of length $\ell$.
Write $9=\alpha+\alpha^{-1}$ and $V_\ell=\alpha^\ell+\alpha^{-\ell}$, so $V_0=2$, $V_1=9$,
$V_{\ell+1}=9V_\ell-V_{\ell-1}$. Since
$\prod_{t=0}^{\ell-1}(x-2\cos(2\pi t/\ell))=V_\ell-2$ for $x=\alpha+\alpha^{-1}$,
\[
\det G_L=100\cdot 7^{c-1}\prod_{i=1}^{c}\frac{V_{\ell_i}-2}{7}.
\]
Moreover $V_\ell-2=(\alpha^{\ell/2}-\alpha^{-\ell/2})^2$ equals $7W_\ell^2$ for odd $\ell$ and
$77U_\ell^2$ for even $\ell$, with integers $U_\ell,W_\ell$. Hence
$\det G_L=100\cdot7^{c-1}\cdot 11^{e}\cdot N^2$ for an integer $N$, where $e$ is the number of
even parts. The $7$-adic valuation of $\det G_L=(\det B)^2$ is even, so $c-1$ is even.
\end{proof}

This is the $k=10$ case of the parity theorem of Philbrook and Peet~\cite[Theorem~6.1]{PP}.
It excludes the ten profiles of Table~\ref{tab:profiles} with $c$ even. In Lean the
valuation is computed profile by profile rather than by the closed formula.

\subsection[The mixed seven- and three-cycle profile]{\texorpdfstring{The profile $7^9+3^{10}$}{Mixed seven- and three-cycles}}

\begin{proposition}\label{prop:mixed}
The profile $7^9+3^{10}$ is impossible.
\end{proposition}

\begin{proof}
Take a row cycle $h$ of length $3$. By~\eqref{eq:m}, $\sum_j\ell_jv_{hj}=30=\sum_j\ell_jv_{hj}^2$,
so every $v_{hj}\in\{0,1\}$. For a column cycle $j$ of length $7$, $3u_{hj}=7v_{hj}$ then forces
$v_{hj}=0$. Take a row cycle $i$ of length $7$. For a column cycle $j$ of length $3$,
$7u_{ij}=3v_{ij}$ makes $v_{ij}$ a multiple of $7$, and $3v_{ij}^2\le\sum_j\ell_jv_{ij}^2=98$
forces $v_{ij}=0$. So $v_{ij}v_{hj}=0$ for every $j$, and the left side of~\eqref{eq:cross} is
$0$, not $7\cdot3=21$.
\end{proof}

\subsection{Twenty-five odd profiles: local counts}\label{sec:odd}

The remaining arithmetic step uses a counting invariant of quadratic forms over a finite ring.
Fix an odd prime $p$ and $m\ge1$, put $R=\Z/p^{2m}\Z$, $s=p^m$ and $t=p^{2m-1}$. For a symmetric
integer matrix $M$ let $q_M(x)=x^{\top}Mx$ on $R^n$, and define the \emph{contrast}
\[
\kappa(M)=\#\{x\in R^{n}: q_M(x)=0\}-\#\{x\in R^{n}: q_M(x)=t\}.
\]
We use $(p,m)=(7,1)$, so $R=\Z/49\Z$ and $t=7$, and $(p,m)=(5,2)$, so $R=\Z/625\Z$ and $t=125$.
Write $|y|^2=y^{\top}y$.

\begin{lemma}[cosets of $sR^n$]\label{lem:coset}
For every $y_0\in R^n$,
$\#\{z: |y_0+sz|^2=0\}\ \ge\ \#\{z: |y_0+sz|^2=t\}$, where $z$ runs over
$(\Z/p^m\Z)^n$, so that $y_0+sz$ runs once over the coset $y_0+sR^n$.
\end{lemma}

\begin{proof}
If every coordinate of $y_0$ is divisible by $s$, every element of the coset is $sy'$ and
$|sy'|^2=p^{2m}|y'|^2=0$, so the right side is $0$. Otherwise let $p^j$ ($0\le j<m$) be the
largest power of $p$ dividing every coordinate of $y_0$ modulo $s$, and write $y_0=p^ju+sy_1$
with $u$ having a coordinate prime to $p$. Replacing $z$ by $z+y_1$ we may take $y_1=0$. Then
\[
|p^ju+sz|^2=p^{2j}|u|^2+2p^{m+j}\langle u,z\rangle+p^{2m}|z|^2\equiv
p^{2j}|u|^2+2p^{m+j}\langle u,z\rangle \pmod{p^{2m}} .
\]
As $z$ varies, $\langle u,z\rangle$ is uniformly distributed modulo $p^m$, because $u$ has a unit
coordinate, so (as $2$ is a unit) the value is uniformly distributed over the residue class
$p^{2j}|u|^2+p^{m+j}\Z$ modulo $p^{2m}$. Both $0$ and $t=p^{2m-1}$ are divisible by $p^{m+j}$,
since $m+j\le 2m-1$. Hence either both lie in that class and are hit equally often, or neither
is hit.
\end{proof}

\begin{lemma}[transfer]\label{lem:transfer}
Let $G$ be a symmetric integer matrix, and suppose there are an integer matrix $N$ and integers
$d\ne0$, $w$ with $NG=dI$ and $wd\equiv s\pmod{p^{2m}}$. If $G=BB^{\top}$ with $B$ a square integer
matrix, then $\kappa(G)\ge 0$.
\end{lemma}

\begin{proof}
From $(NB)B^{\top}=dI$, the square matrix $B^{\top}$ is invertible over $\Q$ with inverse
$NB/d$, so also $B^{\top}(NB)=dI$. Reducing modulo $p^{2m}$, the map $f:x\mapsto B^{\top}x$ on
$R^n$ satisfies $f(wNBy)=wd\,y=sy$, so its image $L$ contains $sR^n$ and is a union of cosets
of $sR^n$. Since $q_G(x)=|B^{\top}x|^2$, each value $y\in L$ is taken by exactly $\#\ker f$
vectors $x$, and
\[
\kappa(G)=\#\ker f\cdot\sum_{\text{cosets } y_0+sR^n\subseteq L}
\Bigl(\#\{y\in y_0+sR^n:|y|^2=0\}-\#\{y\in y_0+sR^n:|y|^2=t\}\Bigr),
\]
which is $\ge0$ by Lemma~\ref{lem:coset}.
\end{proof}

\begin{proposition}\label{prop:odd}
For each of the $25$ profiles marked ``contrast'' in Table~\ref{tab:profiles}, with the modulus
shown there, there are $N,d,w$ as in Lemma~\ref{lem:transfer} for $G=G_L$, and $\kappa(G_L)<0$.
For the two profiles $5^9+3^{16}$ and $15^5+3^6$ (modulus $49$) the contrast is $-7^{105}$ and
$-7^{98}$ respectively. Hence, by Lemmas~\ref{lem:gramfactor} and~\ref{lem:transfer}, none of
these $25$ profiles occurs.
\end{proposition}

Proposition~\ref{prop:odd} is a computation. The certificates $N$ are scaled inverses of $G_L$,
stored as integer matrices and checked exactly, and the contrasts are evaluated exactly from the
cycle structure of $L$; both steps are checked in Lean. The list includes the Hamiltonian
profile $93$. Lemma~\ref{lem:coset} and Lemma~\ref{lem:transfer} are the paper versions of the
Lean statements \lean{gram_contrast_nonneg_of_scaled_image}, \lean{integer_gram_has_reduced_scaled_image}
and \lean{no_integral_gram49_of_negative_contrast} / \lean{no_integral_gram625_of_negative_contrast}.

For an independent way to recompute the signs, let $R=p^{2m}$ and diagonalize the explicit $G_L$ by symmetric elimination modulo $p^{2m+8}$. Choose a pivot of least $p$-adic valuation $v$; if it occurs only off the diagonal at $(i,j)$, add basis vector $j$ to $i$ to obtain a diagonal pivot of valuation $v$ (the prime is odd). For each remaining column subtract a multiple of the pivot column to zero its pivot entry and make the same row operation. The multiple is obtained by dividing both entries by $p^v$ and inverting the unit part of the pivot. Write $a_i$ for the resulting diagonal residues modulo $R$. Start $H_0(0)=1$, $H_0(t)=0$ for $t\ne0$, and iterate
\[
H_i(t)=\sum_{x\in\mathbb Z/R\mathbb Z} H_{i-1}(t-a_ix^2).
\]
Then the desired contrast is $H_{93}(0)-H_{93}(p^{2m-1})$. The pivots in all these cases have valuations at most $m$. This also supplies the hypothesis about $N,d,w$, not just the signs. Indeed
$G_L$ is nonsingular (its smallest eigenvalue is at least $7$).
The reduction modulo $p^{2m}$ has elementary-divisor valuations at most $m$,
by the invertible row and column operations just described. Thus all the
$p$-adic valuations of the integer Smith invariants of $G_L$ are at most $m$:
an invariant divisible by $p^{m+1}$ would still be detected modulo $p^{2m}$.
If $d$ is the largest integer Smith invariant, then $N=dG_L^{-1}$ is integral
and $v_p(d)\le m$. This is exactly the solvability condition for
$wd\equiv p^m\pmod{p^{2m}}$. Neither the sign check nor this image check
requires a supplied witness matrix.

\subsection[Three 31-cycles]{\texorpdfstring{The profile $31^3$}{Three 31-cycles}}\label{sec:31}

The remaining profile has three cycles of length $31$. Here $\gcd(\ell_i,\ell_j)=31$, so
Lemma~\ref{lem:period} gives nothing, and this profile is not disposed of by either of the
preceding arithmetic rosters. We argue directly on the blocks. Index each cycle by $\Z/31\Z$ in cyclic order, so that two rows $r,r'$ of the same
row cycle are disjoint exactly when $r'-r=\pm1$, and similarly for columns.

\begin{lemma}[blocks are circulant or Hankel]\label{lem:wave}
Let $X$ be a $0/1$ matrix indexed by $\Z/31\Z\times\Z/31\Z$ with $Z_{31}X=XZ_{31}$. Then either
$X[r,s]$ depends only on $s-r$ (\emph{circulant}) or $X[r,s]$ depends only on $r+s$
(\emph{Hankel}). If $X$ has a row sum other than $0$ and $31$, exactly one of these holds.
\end{lemma}

\begin{proof}
The hypothesis says $X[r+1,s]+X[r-1,s]=X[r,s+1]+X[r,s-1]$. Put $D(r,s)=X[r+1,s]-X[r,s+1]$; the
hypothesis is $D(r,s)=D(r-1,s-1)$, so $D$ depends only on $k=r-s$, say $D=\delta(k)$. Let
$g_k(n)=X[n+k,n]$ be the $k$-th diagonal. Then $g_{k+1}(n)=g_{k-1}(n+1)+\delta(k)$ for all $n$.
Since entries are $0$ or $1$, if $\delta(k)=\pm1$ then $g_{k+1}$ and $g_{k-1}$ are constant, and
if $\delta(k)=0$ then $g_{k+1}$ is a shift of $g_{k-1}$. Because $31$ is odd, the steps
$k\mapsto k+2$ pass through every diagonal. So if some $\delta(k)\ne0$, some diagonal is constant,
and then every diagonal is constant, that is, $X$ is circulant. If every $\delta(k)=0$, then
$g_{k+2j}(n)=g_k(n+j)$, so $X[r,s]=X[\tfrac{r+s+k}{2},\tfrac{r+s-k}{2}]$ (halving in $\Z/31\Z$),
which depends only on $r+s$. A matrix that is both circulant and Hankel is invariant under
$(r,s)\mapsto(r,s+2)$, hence has constant rows, so its row sums are $0$ or $31$.
\end{proof}

\begin{lemma}[normal form]\label{lem:normal}
After reversing the orientation of some row and column cycles, every block $A_{ij}$ is
circulant, $A_{ij}[r,s]=\mathbf 1_{F_{ij}}(s-r)$ for subsets $F_{ij}\subseteq\Z/31\Z$. The sizes
$|F_{ij}|$ form a Latin square on $\{2,3,5\}$, and for $\lambda_F(\delta)=\#\{(x,y)\in F^2:x-y=\delta\}$
and $\mu_{F,F'}(\delta)=\#\{(x,y)\in F\times F':x-y=\delta\}$,
\begin{align}
\sum_j\lambda_{F_{ij}}(\delta)&=\begin{cases}0,&\delta=\pm1,\\1,&\delta\ne0,\pm1,\end{cases}\label{eq:within}\\
\sum_j\mu_{F_{ij},F_{hj}}(\delta)&=1\qquad\text{for all }\delta\text{ and }i\ne h.\label{eq:between}
\end{align}
\end{lemma}

\begin{proof}
With all lengths $31$, Lemma~\ref{lem:block} gives $u_{ij}=v_{ij}$, $\sum_jv_{ij}=10$ and
$\sum_jv_{ij}^2=38$, whose only solution is $\{5,3,2\}$; and \eqref{eq:cross} gives
$\sum_jv_{ij}v_{hj}=31$ for $i\ne h$, which among permutations of $(5,3,2)$ holds exactly when the
two rows differ in every position. So the degrees form a Latin square, and no block has row sum
$0$ or $31$. By Lemma~\ref{lem:wave} each block has a well-defined type, circulant or Hankel.

Rows $r$ of cycle $i$ and $r'$ of cycle $h\ne i$ meet in exactly one column. If $A_{ij}$ and
$A_{hj}$ have the same type, their contribution $(A_{ij}A_{hj}^{\top})[r,r']$ depends only on
$r-r'$; if the types differ, it depends only on $r+r'$. The total is $\phi(r-r')+\psi(r+r')=1$,
and since $(r-r',r+r')$ takes every value in $(\Z/31\Z)^2$, $\psi$ is constant. Its value is
$\sum v_{ij}v_{hj}/31$ over the blocks $j$ of different type, and no nonempty proper subset of
the products $\{15,6,10\}$ has a sum divisible by $31$. So the types of rows $i$ and $h$ either
agree in every column or differ in every column. Reversing a row cycle ($r\mapsto-r$) swaps the
type of every block in its row; reversing a column cycle swaps every block in its column. Reverse
the row cycles whose types differ from row $0$, then the column cycles where row $0$ is Hankel.
Reversal keeps adjacency $r\pm1$, so it commutes with $Z_{31}$, and all blocks are now circulant.

For circulant blocks, rows $r$ and $r+\delta$ of cycle $i$ share $\sum_j\lambda_{F_{ij}}(\delta)$
columns, which is $0$ for $\delta=\pm1$ (disjoint rows) and $1$ otherwise; this is
\eqref{eq:within}. Rows $r$ of cycle $i$ and $r+\delta$ of cycle $h$ share
$\sum_j\mu_{F_{ij},F_{hj}}(\delta)$ columns, which is $1$; this is \eqref{eq:between}.
\end{proof}

\begin{proposition}\label{prop:31}
There are no subsets $F_{ij}$ of $\Z/31\Z$ ($i\in\{0,1\}$, $j\in\{0,1,2\}$) with sizes given by
two rows of a Latin square on $\{2,3,5\}$ that satisfy \eqref{eq:within} for $i=0,1$ and
\eqref{eq:between} for $(i,h)=(0,1)$. Hence the profile $31^3$ is impossible.
\end{proposition}

This is a finite check, which we describe in a form a reader can rerun, and which is also
certified in Lean.

\emph{Row families.} By \eqref{eq:within}, each row $(F_{i0},F_{i1},F_{i2})$, with sizes
$5,3,2$ in some order, is a difference family in $\Z/31\Z$ covering every nonzero difference
except $\pm1$ exactly once: $20+6+2=28$ differences. Up to translation there are $182$ admissible
$5$-sets and $104$ admissible $3$-sets; the $2$-set is then forced, since the two missing
differences form a pair $\pm x$. This gives $136$ row families, reflections counted separately.

\emph{Pairs of rows.} Permute the block columns so that row $0$ has sizes $(5,3,2)$. Row $1$'s
sizes are then a derangement, $(3,2,5)$ or $(2,5,3)$. Translating the whole of row $1$ fixes the
shift in its first block; the other two shifts $s_1,s_2$ range over $\Z/31\Z$.
Equation~\eqref{eq:between} says that the three cross-difference multisets
$F_{0j}-F_{1j}-s_j$ partition $\Z/31\Z$.

\emph{Count.} Of the $136\times136\times2=36{,}992$ cases, only $1{,}120$ have all three
cross-difference multisets free of repetitions. Among these, $120$ partial shift choices,
spread over $116$ of the $1{,}120$ cases, make the first two multisets disjoint. No completed
choice covers $\Z/31\Z$; among all completions of those partial choices, the best
covers $27$ of the $31$ residues.

\emph{An independent short test.} For a repetition-free candidate let $D_j$ be its
unshifted cross-differences and let $b_j=|D_j|$ (a permutation of $15,6,10$).
A partition of $\mathbb F_{31}$ has vanishing power sums in degrees one through
four. Fix $s_0=0$. Given $s_1$, the first moment forces
\[
 s_2=b_2^{-1}\left(\sum_{j=0}^2\sum_{x\in D_j}x-b_1s_1\right)\pmod {31}.
\]
For each of the $1{,}120\cdot31=34{,}720$ choices form all $x-s_j$ and check
the next three power sums successively modulo $31$. Exactly $1{,}152$ choices
survive the second moment, $44$ survive the third and none survives the fourth.
Here translation orbits can be enumerated simply by choosing the lexicographically
least of $F-a$ ($a\in F$), after sorting residues in $0,\ldots,30$. No orientation
quotient or division by a stabilizer is used. This test uses necessary conditions only;
its zero count suffices.

The certified version is the Lean route. It encodes the same conditions on the first rows of the
blocks (the structure \lean{TwoBank31}), derives them without first aligning orientations, and
closes every case by a recorded local witness checked by the kernel.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By Lemma~\ref{lem:gram} a $93_{10}$ has a profile $L$, and by Lemmas~\ref{lem:block}--\ref{lem:four}
and Proposition~\ref{prop:coverage}, $L$ is in Table~\ref{tab:profiles}. Propositions~\ref{prop:even},
\ref{prop:mixed}, \ref{prop:odd} and~\ref{prop:31}, with Lemma~\ref{lem:gramfactor}, exclude every
entry.
\end{proof}

\begin{remark}
An earlier written version of this proof used a different arithmetic step: Hasse--Minkowski
invariants at $2$, $3$, $5$ and $7$ for the $25$ profiles of Proposition~\ref{prop:odd}. That
version was not formalized and is not relied on here.
\end{remark}

\section{Companion results and open cases}\label{sec:companions}

\subsection[Order 113, degree 11]{\texorpdfstring{$113_{11}$}{Order 113 degree 11}}
For $v=113$, $k=11$ the same front half gives $19$ profiles after coverage ($17{,}635{,}015$
partitions, a $7{,}635$-node search). Two or three rows of the moment and period conditions exclude
$17$ of them. The profile $3+5+15^7$ needs more: the $15$-blocks are circulant, a degree census
over row and column types is checked in shards, and a class-sum identity modulo $15$ gives a
contradiction. Lean proves the two halves (only $113$ or $3+5+15^7$; not $3+5+15^7$), and
Theorem~\ref{thm:113} is their immediate combination. 
\emph{Written corollary using published computation.}
With a single $113$-cycle the incidence matrix comprises one block. The wave
argument of Lemma~\ref{lem:wave} uses only odd cycle length, so the block is
circulant after a possible reversal. Its first row therefore gives a
$(113,11)$ modular Golomb ruler: repeated nonzero differences would give two
rows meeting in two columns. Buratti and Stinson~\cite[Theorem~2.3(9) and
Table~1]{BS} exclude such rulers for $111\le v\le119$. Combined with
Theorem~\ref{thm:113} this excludes $113_{11}$ as a written corollary,
not as a second standalone kernel-checked nonexistence theorem. The Lean
endpoint that draws this conclusion takes \lean{NoModularGolombRuler113}
as a named hypothesis; it does not recheck the published ruler computation.

\subsection[Order 75, degree 9]{\texorpdfstring{$75_9$}{Order 75 degree 9}}
For $v=75$, $k=9$ the front half and a $33$-profile coverage over $235{,}858$ partitions,
followed by $18$ exclusions, leave $15$ profiles; one is the Hamiltonian profile $75$, which
reduces to a $(75,9)$ modular Golomb ruler. An exhaustive search, split into $49$ kernel-checked
pieces, shows that none exists. This is Theorem~\ref{thm:75}, and leaves $14$ profiles. Four
of them, $15^4+5^3$, $12^6+3$, $12^5+6^2+3$ and $10^6+5^3$, are excluded in Lean by a
clique argument on admissible row vectors.

Two more are excluded by the parity theorem of Philbrook and Peet~\cite[Theorem~6.1]{PP}, which
applies to profiles with an even number of cycles. We formalize it for these two profiles, using
the determinant argument of Proposition~\ref{prop:even} at $k=9$.\footnote{The profile
$12^5+6^2+3$ also has an even number of cycles ($c=8$), so~\cite[Theorem~6.1]{PP} excludes it as
well; its Lean exclusion above uses a different argument.}

\begin{proof}[Proof of Theorem~\ref{thm:75par}]
Let $L$ be either profile, with $c$ cycles ($c=14$ or $16$), and let $Z_L$ be the adjacency
matrix of its disjoint union of cycles. By Lemma~\ref{lem:gramfactor} with $k=9$,
$G_L=8I+J-Z_L=BB^{\top}$ for a square integer matrix $B$. Put $H=8I-Z_L$. Every row of $H$ sums to $6$,
so $G_L=H(I+\tfrac16\mathbf{1}\mathbf{1}^{\top})$ and $\det(I+\tfrac16\mathbf{1}\mathbf{1}^{\top})=1+\tfrac{75}{6}$.
Hence $6\det G_L=81\det H$. The matrix $H$ is block diagonal, one block $8I-Z_\ell$ per cycle, and
\[\det(8I-Z_3)=486=2\cdot3^5,\qquad \det(8I-Z_6)=238140=2^2\cdot3^5\cdot5\cdot7^2.\]
So $v_3(\det H)=5c$ and $v_3(\det G_L)=4+5c-1=3+5c$, which is odd for $c=14$ and $c=16$. But
$\det(BB^{\top})=(\det B)^2$ has even valuation at every prime.
\end{proof}

The $3$-adic computation applies exactly to the profiles made of $3$- and $6$-cycles with $c$
even. Among the $14$ remaining profiles these are the two above. With them, $8$ of the $14$
profiles remain.

\begin{remark}[Scope of companion results]\label{rem:open}
The unconditional headline is the impossibility of $93_{10}$. No unrestricted $75_9$ or $113_{11}$ nonexistence result is claimed as one of the kernel-checked conclusions of this paper. In particular, the certified result for $113_{11}$ restricts the leave profile; using a separate modular-ruler nonexistence result is an additional inference. For $75_9$ our profile exclusions alone do not exhaust the surviving list.
\end{remark}

\section{Formal verification and reproducibility}\label{sec:lean}

The headline theorem and the listed formal companion statements are formalized
in Lean~4 with Mathlib in one standalone Lake project,
\lean{symconf-deficiency-two-lean}. The main statement is about the literal incidence matrix:

\begin{quote}\small
\lean{theorem Symconf93.no_unrestricted_incidence93 :} $\neg\,\exists$ \lean{A : Int93, Incidence93 A}
\end{quote}
where \lean{Int93} is the type of $93\times93$ integer matrices and \lean{Incidence93 A} says
that every entry is $0$ or $1$, every row and column has sum $10$, and two distinct rows share at
most one column. Nothing about cycles, blocks or profiles appears in the hypotheses; the leave
graphs and their profile are derived. No \lean{sorry}, \lean{axiom}, \lean{native_decide},
\lean{implemented_by} or \lean{extern} occurs in the sources. Finite searches are checked by the
kernel with \lean{decide +kernel}.

\begin{table}[ht]
\centering
\footnotesize
\begin{tabular}{p{3.49cm}p{4.51cm}p{5.6cm}}
\toprule
step & Lean file & theorem\\
\midrule
Lemmas \ref{lem:gram}--\ref{lem:period}, profile facts & \lean{Symconf93/ActualSieveInput} and front-half modules & \lean{physical_profile_mem_parity_free}\\
Lemma \ref{lem:four} & \lean{Symconf93/ProfileSieve93} & \lean{true_profile_passes_sieve}\\
Lemma \ref{lem:gramfactor} & \lean{Symconf93/Terminal93} & \lean{physical_profile_gram_factor}\\
Prop.~\ref{prop:coverage} (4,176 nodes) & \lean{Symconf93/ExactCoverageParallel93} & \lean{exact_original_coverage93}\\
Prop.~\ref{prop:even} (10 profiles) & \lean{Symconf93/EvenCatalogueProof93} & \lean{no_original_even_profile_gram}\\
Prop.~\ref{prop:mixed} & \lean{Symconf93/ActualSieveInput} & \lean{no_three_seven_original_profile}\\
Lemma \ref{lem:transfer} & \lean{Symconf93/GramCongruence93} & \lean{no_integral_gram49_of_negative_contrast}, \lean{no_integral_gram625_of_negative_contrast}\\
Prop.~\ref{prop:odd}, modulus 49 (2) & \lean{Symconf93/PivotFreeQ49Terminal} & \lean{AffineFiber49.no_integral_gram49_without_pivots}\\
Prop.~\ref{prop:odd}, modulus 625 (23) & \lean{Symconf93/PivotFreeQ625Terminal} & \lean{AffineFiber625.no_integral_gram625_without_pivots}\\
Prop.~\ref{prop:31}, reduction & \lean{Symconf93/Actual31Bridge} & \lean{actual_31cubed_to_two_bank}\\
Prop.~\ref{prop:31}, finite analysis & \lean{Symconf93/DegreeFiveEndgame31} (29 \lean{DoubleCell} files) & \lean{no_two_bank31}\\
assembly & \lean{Symconf93/Terminal93}, \lean{OriginalModularJoin93} & \lean{no_unrestricted_incidence93_of_certified_gates}\\
Theorem \ref{thm:main} & \lean{Symconf93/OriginalIncidence93Complete} & \lean{no_unrestricted_incidence93}\\
\midrule
Theorem \ref{thm:113} & \lean{Symconf113/OneProfile113}, \lean{ResidualFinal113} & \lean{incidence113_two_profiles}, \lean{no_residual_incidence113}\\
Theorem \ref{thm:75} & \lean{Symconf75/NoRuler75}, \lean{Hamiltonian75} & \lean{noModularGolombRuler75}, \lean{no_hamiltonian_incidence75}\\
$75_9$: 14 profiles & \lean{Symconf75/Reduction75} & \lean{incidence75_fourteen_profiles}\\
$75_9$: four exclusions & \lean{Symconf75/VecCliqueChecks75} & \lean{VecClique.no_profile15}, \lean{no_profile12a}, \lean{no_profile12b}, \lean{no_profile10}\\
Theorem \ref{thm:75par} & \lean{Symconf75/EvenParity75} & \lean{no_ordered_profileSix11}, \lean{no_ordered_profileSix9}, \lean{incidence75_twelve_profiles}\\
\bottomrule
\end{tabular}
\caption{Where each step is proved. Theorem names are in the namespace of their file's directory
(\texttt{Symconf93}, \texttt{Symconf113}, \texttt{Symconf75}).}
\label{tab:lean}
\end{table}

\subsection*{Versions}
Lean \lean{v4.31.0-rc1} (commit \lean{fd009949}); Mathlib at commit
\[\texttt{0ed37c9258f123a2c76a2175596f75c2bd50f941};\]
every transitive dependency is pinned in \lean{lake-manifest.json}.

\subsection*{Build}
Download \href{https://github.com/jjtripodo-lgtm/symconf93-lean/blob/f0d8054c14bd20f5f42b4827a5c554be0b81aa72/symconf-deficiency-two-lean.zip}{the original Lean proof archive}.
It contains the complete Lake project, pinned dependencies, axiom audit, and
build receipt. Unpack the archive before running these commands. The manuscript
gives the data and algorithms for its independent finite checks.
\begin{quote}\small
\lean{lake build}\quad(default target \lean{SymconfDeficiencyTwo}: $59_8$ and $93_{10}$)\\
\lean{lake build Symconf113 Symconf75}\\
\lean{lake env lean AuditAxioms.lean}
\end{quote}
Recorded times on a 4-core, 15\,GB Linux machine (24 November 2026): from an empty build
directory with Mathlib compiled from source (the Mathlib cache was unreachable), the default
target built in about $57$ minutes ($3{,}330$ jobs). With compiled Mathlib reused, a fresh clone
rebuilt every \lean{Symconf} module of all three targets in $10$ minutes $24$ seconds
($3{,}348$ jobs); the longest single module is \lean{ProfileExclusions113} (about $6.5$ minutes).
Some $75$ and $113$ modules peak near $11$\,GB of memory. The module \lean{EvenParity75},
added afterwards, builds in about $10$ seconds; \lean{lake build Symconf75} then completes with
$3{,}122$ jobs.

\subsection*{Axiom audit}
\lean{lake env lean AuditAxioms.lean} reports, for each endpoint,
\begin{quote}\footnotesize
\lean{Symconf93.no_unrestricted_incidence93}: \lean{[propext, Classical.choice, Quot.sound]}\\
\lean{Symconf113.incidence113_two_profiles}: \lean{[propext, Classical.choice, Quot.sound]}\\
\lean{Symconf113.no_residual_incidence113}: \lean{[propext, Classical.choice, Quot.sound]}\\
\lean{Symconf75.noModularGolombRuler75}: \lean{[propext, Classical.choice, Quot.sound]}\\
\lean{Symconf75.no_hamiltonian_incidence75}: \lean{[propext, Classical.choice, Quot.sound]}\\
\lean{Symconf75.incidence75_fourteen_profiles}: \lean{[propext, Classical.choice, Quot.sound]}\\
\lean{Symconf75.VecClique.no_profile15}: \lean{[propext, Classical.choice, Quot.sound]}\\
\lean{Symconf75.VecClique.no_profile12a}: \lean{[propext, Classical.choice, Quot.sound]}\\
\lean{Symconf75.VecClique.no_profile12b}: \lean{[propext, Classical.choice, Quot.sound]}\\
\lean{Symconf75.VecClique.no_profile10}: \lean{[propext, Classical.choice, Quot.sound]}\\
\lean{Symconf75.no_ordered_profileSix11}: \lean{[propext, Classical.choice, Quot.sound]}\\
\lean{Symconf75.no_ordered_profileSix9}: \lean{[propext, Classical.choice, Quot.sound]}\\
\lean{Symconf75.incidence75_twelve_profiles}: \lean{[propext, Classical.choice, Quot.sound]}

\end{quote}
that is, only \lean{propext}, \lean{Classical.choice} and \lean{Quot.sound}.

\paragraph{Provenance.}
John Tripodo directed the project. OpenAI and Anthropic models contributed to the mathematics, manuscript, search programs, formalization and internal checks. The headline nonexistence theorem was checked by the Lean kernel; the formal statements and the scope of the companion results are specified above. No independent human referee report is claimed.

\appendix
\section[Proofs of the initial reductions]{Proofs of Lemmas~\ref{lem:gram}--\ref{lem:period}}\label{app:front}

\begin{proof}[Proof of Lemma~\ref{lem:gram}]
A line has $k$ points, each on $k-1$ further lines, and two lines share at most one point, so a
line meets exactly $k(k-1)$ other lines and is disjoint from $v-1-k(k-1)=2$. Hence $(AA^\top)$ has
diagonal $k$, entry $1$ for meeting lines and $0$ for disjoint ones, which is \eqref{eq:gram} with
$R$ symmetric, $0/1$, zero on the diagonal and with row sums $2$; the same holds for points, by
duality. A simple $2$-regular graph is a disjoint union of cycles of length at least $3$. Since
$A$ is square with all line sums $k$, $JA=AJ=kJ$, and expanding $(AA^\top)A=A(A^\top A)$ with
\eqref{eq:gram} gives $RA=AC$.

The matrices $AA^\top$ and $A^\top A$ have the same eigenvalues. Their common constant
direction has eigenvalue $k^2$, and on its orthogonal complement $J=0$.
Using \eqref{eq:gram} on this complement (and the common eigenvalue $2$ on constants),
we get the same spectrum for $R$ and $C$. The
spectrum of a disjoint union of cycles determines its cycle lengths: for $n\ge3$, the eigenvalue
$2\cos(2\pi/n)$ has multiplicity $2$ in $C_\ell$ if $n\mid\ell$ and $0$ otherwise, so the spectrum
gives $F(n)=\#\{i:n\mid\ell_i\}$ for every $n\ge3$, and $\#\{i:\ell_i=n\}=F(n)-\sum_{q\ge2}\#\{i:\ell_i=qn\}$
is recovered by downward induction on $n$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:block}]
In block form $RA=AC$ reads $Z_iA_{ij}=A_{ij}Z_j$, where $Z_\ell$ is the adjacency matrix of the
cycle $C_\ell$. Applying both sides to $\mathbf 1$ gives $Z_i(A_{ij}\mathbf1)=2A_{ij}\mathbf1$; the
eigenvalue $2$ of a cycle has the constants as its eigenspace, so $A_{ij}$ has constant row sum
$u_{ij}$. Applying $\mathbf1^\top$ on the left gives constant column sums $v_{ij}$ in the same way,
and counting the ones of $A_{ij}$ gives $\ell_iu_{ij}=\ell_jv_{ij}$. Summing the row sums over the
$\ell_i$ lines of cycle $i$ gives $\sum_j\ell_iu_{ij}=k\ell_i$, the first part of \eqref{eq:m}.
For the second, sum $(AA^\top)_{rr'}$ over all pairs $r,r'$ in cycle $i$. Column $c$ in cycle $j$
contributes $v_{ij}^2$, so the total is $\sum_j\ell_jv_{ij}^2$; by \eqref{eq:gram} it is
$(k-1)\ell_i+\ell_i^2-2\ell_i=\ell_i(\ell_i+k-3)$. Summing instead over $r$ in cycle $i$ and $r'$
in cycle $h\neq i$ gives $\sum_j\ell_jv_{ij}v_{hj}$ on one side and $\ell_i\ell_h$ on the other,
since $R$ has no entries between different cycles. This is \eqref{eq:cross}.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:period}]
Work over $\mathbb C$. If $Z_jy=\mu y$ then $Z_i(A_{ij}y)=\mu A_{ij}y$, so each column of $A_{ij}$
lies in the sum of the eigenspaces of $Z_i$ whose eigenvalues are also eigenvalues of $Z_j$. The
eigenspace of $Z_i$ for $2\cos(2\pi a/\ell_i)$ is spanned by $r\mapsto e^{\pm2\pi\mathrm iar/\ell_i}$.
If $2\cos(2\pi a/\ell_i)=2\cos(2\pi b/\ell_j)$ then $a\ell_j\equiv\pm b\ell_i\pmod{\ell_i\ell_j}$,
so $\ell_i\mid a\ell_j$ and $(\ell_i/g)\mid a$. Then $e^{2\pi\mathrm iar/\ell_i}$ has period $g$ in
$r$. So every column of $A_{ij}$ is $g$-periodic, which is the first claim.

Now take lines $r$ and $r+\delta$ of cycle $i$, $0<\delta<\ell_i$. They are distinct, so they share
at most one point. For each $j$ with $\gcd(\ell_i,\ell_j)\mid\delta$, the two lines have the same
row in $A_{ij}$, so they share all $u_{ij}$ of its ones. Summing over such $j$ gives
$Q_i(\delta)\le1$.
\end{proof}

\end{document}